\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Oscillations and minimal formats}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Oscillations and minimal formats]{Low-rank oscillations and minimal formats of trilinear tensors over finite fields}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
Through geometric rank four a nonconstant leading analytic jump is one in odd extension degrees and zero in even degrees. The indicator of extension degrees not divisible by three first occurs at geometric rank five and format $6\times6\times6$, also when the slice jump is prescribed to agree. We investigate joint laws of analytic and slice rank and minimum formats at fixed geometric baselines.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}
For a trilinear form over a finite field the top components of a contraction locus govern the leading analytic rank. A component may become rational only after an extension. We ask how small a tensor can exhibit a given pattern and how independently the analytic and slice jumps can vary.

Tomar \cite{r18:tomar} answers Questions~17.5 and 17.7 of Ganz \cite{an15:Ganz} for the analytic pattern and prime distribution, and gives a counterexample to the proposed general bound in Question~17.4. The low-rank comparison in \cite{r18:tomarlow} is relevant to Question~17.6. We concentrate on the joint laws, the rank-four boundary and the first cubic period. The leading analytic jump is the leading integer in the asymptotic expansion minus the geometric rank.

Throughout the introduction $T:X\times Y\times W\to\mathbf F_q$
is a trilinear form on finite-dimensional vector spaces, and its
format is the ordered triple of their dimensions. Over an extension
of degree $m\ge1$ write $Q=q^m$ and use the same letter for the
scalar extension of the form. A top component means a geometric
irreducible component of maximal dimension. We call it rational
over a field when it is defined over that field, without any
assumption of birational parametrizability.

Over a field of size $Q$, the analytic rank of $T$ is $-\log_Q\Pr_{x,y}\{T(x,y,-)=0\}$, with the inputs
independent and uniform. The geometric rank is the codimension of
this zero locus over an algebraic closure. A slice is a product of a
linear form in one variable and a bilinear form in the other two.
Slice rank is the minimum number of slices in a sum. Its jump is the
difference between this minimum over the field in question and the
minimum over its algebraic closure. The two jumps thus use their own
geometric baselines. More precisely, write $g$ for geometric rank.
The leading analytic jump is the integer-valued periodic function
$\delta$ for which the analytic rank is
$g+\delta(m)+O_T(1/\log Q)$ as $m$ increases. Periodicity gives
uniqueness by taking arbitrarily large integers in each residue
class of a common period. Section~\ref{an15:sec} proves existence.
The two-slot rank for $X,Y$ minimizes the slice count when the
single linear factors may occur only at $X$ and $Y$. The other
two choices are defined by permuting the sites. A law over primes
records the natural densities of the leading values at good primes.

\subsection{Main results}
We first prescribe the distribution without a size constraint. We then impose a bound on the geometric rank and determine the first format in which a cubic period can occur.

\begin{introtheorem}[Realization and distribution]\label{CE}
Every nonnegative integer pattern of period $N$ depending
only on $\gcd(m,N)$, nonincreasing under divisibility and
vanishing at $N$, occurs as the analytic-rank jump along finite
field extensions. A minimizing-stratum test detects rational
geometric top components. For an integral trilinear form the
limiting analytic ranks over primes are values of a class
function on a finite Galois group. The distributions of the
jumps above geometric rank are precisely the finitely supported
rational distributions on the nonnegative integers with positive
mass at zero. A single form realizes each such distribution
for both analytic and slice rank. More generally, any joint
law on pairs of jumps satisfying the same conditions with an
atom at the origin is realizable. Even with geometric rank and
format, the three two-slot ranks do not detect a rational
top component.\prooflink{an15:sec}
\end{introtheorem}

Theorem~\ref{r18:ganzjoint} and Corollary~\ref{r18:ganzlaws}
prove the joint assertion by varying the two jumps independently.
The projection of a top component to each input space gives the lower bounds in the first case with a period of three.

\begin{introtheorem}[The first cubic period]\label{ganz26:main}
For a trilinear form over any finite field of geometric rank
at most four, a nonconstant leading analytic jump is necessarily
one in odd extension degrees and zero in even degrees.
For the jump $\mathbf1_{\{3\nmid m\}}$ in extension degree $m$,
the least geometric rank is five and the componentwise least
format is $(6,6,6)$. Both minima hold also if the slice jump
is required to be the same.
\prooflink{ganz26:sec}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

Each row gives a route to a main result. The left column names the input, the middle column records the operation, and the shaded boxes link to the corresponding statements. The hypotheses of each row are those of the linked result.
\begin{center}
\begin{tikzpicture}[box/.style={rectangle,draw,rounded corners=2pt,align=center,minimum height=8mm,text width=41mm,font=\small},link/.style={-Stealth,thin}]
\node[box,draw=citeblue,dashed] (a0) at (0,-0.0){Frobenius orbits};
\node[box] (b0) at (5.15,-0.0){Joint realizations};
\node[box,thick,text width=28mm,fill=black!6] (c0) at (9.7,-0.0){Theorem~\ref{CE}};
\draw[link] (a0) -- (b0);\draw[link] (b0) -- (c0);
\node[box,draw=citeblue,dashed] (a1) at (0,-1.15){Projected components};
\node[box] (b1) at (5.15,-1.15){Low-rank exclusion};
\node[box,thick,text width=28mm,fill=black!6] (c1) at (9.7,-1.15){Theorem~\ref{ganz26:main}};
\draw[link] (a1) -- (b1);\draw[link] (b1) -- (c1);
\end{tikzpicture}
\end{center}
\section{Frobenius patterns of analytic rank and their realization}
\label{an15:sec}
For a fixed integral form we ask which
values occur at positive density as the prime varies.
A dimension alone cannot distinguish these values. We retain
the Galois action on certain pieces of the rank loci and then
solve the inverse problem of constructing the action needed
for a specified list of jumps.

Kopparty, Moshkovitz and Zuiddam \cite[Theorems~4 and~8.1]{ar14:KMZ}
identify the geometric rank of an integral tensor with a lower
limit over primes. Ganz
\cite[Theorems~5.2 and~14.1, Questions~17.5--17.7]{an15:Ganz}
describes oscillation over finite extensions and gives examples
from cyclic number fields. Tomar \cite[Theorems~1.4--1.5]{r18:tomar}
already answers Questions~17.5 and~17.7, including the converse
for a prescribed Galois group. The direct prime-varying argument
follows the route suggested in Question~17.7. The complete
directed graph below is the split-coordinate description of
Tomar's finite \'{e}tale construction \cite[Section~4]{r18:tomar}.
It replaces the directed cycle by all ordered pairs of distinct
vertices with independent coefficients. This makes the jump depend only on
the existence of a fixed vertex. Disjoint unions of orbits
within one graph and direct sums of different graphs have
different effects. Together they realize every pattern allowed
by divisibility. The distinction between this analytic result and
the two independently prescribed jumps is essential. We treat the arithmetic statement, its
converse and the extension to slice rank separately. The
arguments here use no simultaneous adelic comparison or
maximal-slope hypothesis.

\subsection{Rank strata and a finite test for a rational top component}
Let $k$ be a finite field or a number field. Consider a
multilinear form $T$ of order at least three on finite-dimensional
spaces over $k$. Group the variables in the first slots into a
tuple $x$ of total dimension $a$, retaining the last two
variables $y,z$ of dimensions $b,c$. Write
$T(x,y,z)=z^t M(x)y$. Put
\[
 X_r=\{x:\rk M(x)=r\},\qquad
 Z=\{(x,y): M(x)y=0\},\qquad g=a+b-\dim Z .
\]
These are reduced loci. Dimensions are geometric and empty
loci can be discarded. The number $g$ is geometric rank. Over
a field with $Q$ elements the analytic rank is
$-\log_Q\operatorname{bias}(T)$ for the average of a
nontrivial additive character on $T$. Averaging over $z$
gives
\begin{equation}\label{an15:count}
 \operatorname{bias}(T)
   =Q^{-a-b}\#Z(\mathbf F_Q)
   =\sum_r Q^{-a-r}\#X_r(\mathbf F_Q),\qquad
 g=\min_r(a+r-\dim X_r).
\end{equation}
Indeed over every open set with a chosen nonzero $r$-minor
of $X_r$, solving for the corresponding $r$ variables makes
the kernel a trivial vector bundle of rank $b-r$. This gives
the dimension formula of \cite[Theorem~3.1]{ar14:KMZ}, also
for more than one variable in $x$.

We give details of the finite description we will use on the
$X_r$. Given a locally closed variety over a perfect field $k$,
one can partition it into finitely many locally closed pieces
over $k$ isomorphic to nonempty principal open subsets of
irreducible affine hypersurfaces over $k$. The defining
polynomial of each hypersurface may be taken separable in the
last variable over the rational function field of the other
variables. To see this, take an irreducible component over $k$,
away from all the other components. Its function field admits
a separating transcendence basis $t_1,\ldots,t_d$ and a single
separable generator over $k(t_1,\ldots,t_d)$
\cite[Lemma~10.42.3]{an15:Stacks}. Use the primitive numerator
of the minimal polynomial, denoted by $F(t,U)$, taking $F=U$
for a trivial extension. Gauss's lemma gives irreducibility.
The field isomorphism gives inverse rational maps on nonempty
opens, by clearing denominators in the expressions for the
coordinates and their compositions. Shrink the hypersurface
open to a principal one. Remove also the zero set of
$\partial F/\partial U$. This removes intersections of
different geometric factors. None of these factors is lost,
because they are permuted transitively by Galois. Indeed
after normalizing one leading coefficient, the product over
any Galois orbit of factors descends and divides $F$ over $k$.
All factors have multiplicity one by separability and
primitivity. Treat all components this way and iterate on
the closed remainder, whose dimension decreases. This
also works in dimension zero.

Call a chart of $X_r$ of dimension $d$ minimizing if
$a+r-d=g$. The test below can be performed on the
determinantal loci in just the $x$ variables. It does not
require computing the components of the larger zero set $Z$.

\begin{thm}[A criterion on the minimizing strata]\label{an15:test}
Take $k=\mathbf F_q$. Each minimizing chart contributes one
geometric top component of $Z$ for each absolute factor of
its polynomial $F$, equivariantly under Frobenius. If their
number on that chart is $h$, those $h$ components form a
single orbit of length $h$. In particular $Z$ has a top
component defined over $k$ if and only if some minimizing
chart has an absolutely irreducible polynomial. To test this
last condition for a given chart of total polynomial degree
$D$ it suffices to test irreducibility over
$\mathbf F_{q^j}$ for $1\le j\le D$.

More generally, over $\mathbf F_{q^m}$ the number of rational
geometric top components is the sum of $h$ over minimizing
charts with $h\mid m$. This number is independent of the
chosen charts. It answers the minimizing-stratum version of
Question~17.6 of \cite{an15:Ganz}.
\end{thm}
\begin{proof}
Over an absolutely irreducible part of a chart the kernel
bundle is irreducible. For instance the trivializing opens
over a dense open in the base give an irreducible dense
subset, with density on each trivialization. Its dimension
is $d+b-r$. At the maximal dimension this gives a geometric
irreducible component of $Z$ by taking closure. Distinct
disjoint locally closed irreducible subsets of dimension
$\dim Z$ cannot have the same closure, since each contains
a nonempty open there. Conversely a finite partition of a
top component has at least one part dense in the component,
so the list is exhaustive. Taking closures commutes with
the Galois action. The transitivity just proved and cyclicity
of finite field extensions give the orbit lengths. An absolute
factor is defined over the extension of degree $h\le D$,
so testing these finite extensions detects every failure of
absolute irreducibility.

For completeness the criterion gives a terminating procedure
even without an efficient decomposition algorithm. Enumerate
finite lists of charts over $k$ with locally closed domains,
primitive hypersurface equations and inverse maps given by
fractions with nonvanishing denominators on the stated domains.
The preceding construction gives such a list, after shrinking
the opens where necessary. Irreducibility of a fixed polynomial
over a finite field is tested by enumerating possible factors
of bounded total degree. Emptiness, coverage, disjointness,
the rank conditions, the range of each map and both inverse
identities reduce to emptiness of finite systems of polynomial
equations and inequations over the algebraic closure. Adjoin
an inverse to the product of the inequations and test for
the unit ideal by polynomial elimination. Hence a valid list
is eventually found. The integer $g$ is obtained by minimizing
$a+r-d$ on that list.
\end{proof}

\subsection{One Galois group for the primes and all their extensions}
Over a number field $K$ choose a finite Galois extension $L/K$
over which all absolute factors in the preceding charts
are defined. Write $G=\operatorname{Gal}(L/K)$.
For each chart retain one label for each absolute factor
and give that label the cost $a+r-d$. Let $\mathcal P$ be the
resulting finite $G$-set, and $w(P)$ this integer cost. Put
\[
 A(\sigma)=\min_{P:\sigma P=P}w(P),\qquad
 \kappa(\sigma)=\#\{P:\sigma P=P,\ w(P)=A(\sigma)\}.
\]
The label containing the zero tuple in the partition is fixed
by every element. Both functions depend only on the conjugacy
class of the cyclic subgroup generated by $\sigma$.
In particular $A(1)=g$ and $A(\sigma^m)\le A(\sigma)$.

\begin{thm}[Prime limits and their frequencies]\label{an15:prime}
Let $T$ have coefficients in $K$. At a finite place $v$ of
good reduction outside a fixed finite set, write $q_v$ for
the residue cardinality and $\sigma_v$ for an arithmetic
Frobenius representative in $G$. For every $m\ge1$, put
$Q=q_v^m$. The reduction $T_v$ satisfies
\begin{align}
 \operatorname{bias}_{\mathbf F_Q}(T_v)
 &=Q^{-A(\sigma_v^m)}
      \big(\kappa(\sigma_v^m)+O_T(Q^{-1/2})\big),
       \label{an15:bias}\\
 \operatorname{AR}_{\mathbf F_Q}(T_v)
 &= A(\sigma_v^m)-\frac{\log\kappa(\sigma_v^m)}{\log Q}
                 +O_T(Q^{-1/2}/\log Q).\label{an15:ar}
\end{align}
The constants are uniform in $v,m$. For fixed $m$, the
limit points as $\operatorname N v\to\infty$ are exactly
the values of $A(\sigma^m)$ on $G$. Each pair of leading
data $(i,j)$ occurs with natural density
\[
   \frac{\#\{\sigma\in G:(A(\sigma^m),\kappa(\sigma^m))=(i,j)\}}
        {|G|}.
\]
One may prescribe a finite list of tensors and extension
degrees jointly using one common $G$. This gives the
prime-varying assertion in Question~17.7 of \cite{an15:Ganz}
and recovers the lower limit in \cite[Theorem~8.1]{ar14:KMZ}
by taking $K=\Q$, $m=1$.
\end{thm}
\begin{proof}
We give the specialization argument explicitly. Clear finitely
many denominators in the polynomials, the absolute factors
and the inverse chart maps over $L$. Discard the primes
where any relevant leading coefficient or any fixed nonzero
difference distinguishing normalized factors vanishes.
The finite list of polynomial tests for the charts in the
proof of Theorem~\ref{an15:test} remains valid outside finitely
many further primes. Indeed each assertion of emptiness over
$\overline L$ has a Nullstellensatz identity after adjoining
the inverses. An identity of some given degree is a consistent
finite linear system over $L$, hence has a solution over $L$.
Clear its denominators to preserve the identity after reduction.
Nonempty opens over the absolute factors can be witnessed by
one algebraic point apiece, which reduces after a further
finite extension and omission of finitely many primes.
Absolute irreducibility of each normalized absolute factor
persists as well. A proper factorization of fixed degrees is
a finite system in the unknown coefficients, with nonvanishing
conditions ensuring positive degrees. Apply the same emptiness
argument to the finitely many possible degrees. These steps
preserve dimensions since each piece remains open in a
hypersurface of the same dimension. They also give
$\operatorname{GR}(T_v)=g$.

Choose a prime over $v$ in $L$ and omit ramified places.
The action of $Q$-power Frobenius on the geometric labels
is precisely $\sigma_v^m$ by the congruence on coefficients.
Only stable labels can contain $\mathbf F_Q$-points, since
the partition is disjoint. On a stable label the normalized
factor is defined over $\mathbf F_Q$. The chart is an
absolutely irreducible hypersurface with a principal open
condition. Adjoining the inverse to the defining inequation
gives an absolutely irreducible affine variety of bounded
complexity. By Lang--Weil \cite{an15:LW,an15:Tao} it has
$Q^d+O_T(Q^{d-1/2})$ points, uniformly in the indicated fields.
In dimension zero a stable label has exactly one point.
Insert these estimates in \eqref{an15:count}. Terms of larger
integer cost lose at least a full power of $Q$. This gives
\eqref{an15:bias} and then \eqref{an15:ar} by taking logarithms,
as $\kappa\ge1$.

The Chebotarev density theorem \cite{ChebRes} gives the stated
densities since the tests are invariant under conjugation.
Every conjugacy class occurs at arbitrarily large norms, and
any convergent sequence of ranks has a subsequence with a
single conjugacy class. Taking the compositum of the finitely
many extensions proves the joint assertion.
\end{proof}

Over a fixed finite field the same count with the permutation
of the labels given by Frobenius yields the periodicity formula
of Ganz \cite[Theorem~5.2]{an15:Ganz}. In particular if $N$ is
the order of the permutation, the leading jump above geometric
rank depends only on $\gcd(m,N)$, is nonnegative, vanishes at
$N$, and is nonincreasing along divisibility. We now prove
sufficiency of these restrictions.

\subsection{A tensor detecting a fixed vertex}
We first isolate one elementary construction. Let $\Omega$
be a nonempty set of size $n$, with a permutation action of
a finite Galois group over the base field. Over a splitting
field introduce first variables $\lambda_i$ and $\gamma_{ij}$
for ordered pairs $i\ne j$, and second variables $u_i,v_i$,
where $i,j\in\Omega$. Define the bilinear map
\begin{equation}\label{an15:graph}
 B_\Omega((\lambda,\gamma),(u,v))=
 \left(\lambda_i v_i,\ 
     \lambda_i u_i+\sum_{j\ne i}\gamma_{ij}v_j\right)_{i\in\Omega}.
\end{equation}
The corresponding trilinear form is obtained by pairing with
the dual of the output space. Its format is
$(n^2,2n,2n)$. This is equivariant for every permutation
of $\Omega$. Use the simultaneous permutation of the
coordinates and the Galois action on their values to descend
the map, writing $T_\Omega$ for the resulting form. More
explicitly, the fixed vectors on an orbit of a coordinate are
specified by one element of the fixed field of the stabilizer,
the other entries being its conjugates. This field has degree
the orbit size. After scalar extension, the embeddings into
the splitting field give back all coordinates by separability.
The description applies to ordered pairs as well as vertices.

\begin{lem}[Exact count on a complete directed graph]\label{an15:graphlem}
Over $\mathbf F_Q$ let the Frobenius permutation of $\Omega$
have orbits of lengths $f_1,\ldots,f_l$, with $h$ fixed
vertices. Then
\begin{align}
 \# Z(\mathbf F_Q)
 &=Q^{n^2}\left(
     2\prod_{j=1}^l(2-Q^{-f_j})-1
            +h(Q-1)(1-Q^{-1})\right),\label{an15:exact}\\
 \operatorname{GR}(T_\Omega)&=2n-1,\qquad
 \operatorname{SR}_{\mathbf F_Q}(T_\Omega)
      =2n-\mathbf1_{\{h>0\}} .\label{an15:slices}
\end{align}
Here $\operatorname{SR}$ is slice rank over the displayed
field. Geometric rank is $2n-1$ also for the split construction
in characteristic zero.
\end{lem}
\begin{proof}
Write $W=\{i:v_i\ne0\}$ and $S=\{i:\lambda_i=0\}$.
The first equations impose $W\subseteq S$. Both sets are
unions of Frobenius orbits. For $W=\varnothing$ there are
$Q^{n(n-1)}$ choices of $\gamma$, and in each orbit either
$\lambda$ is nonzero and $u$ vanishes, or $\lambda$ vanishes
and $u$ is arbitrary. The resulting contribution is
$Q^{n^2}\prod_j(2-Q^{-f_j})$.

Fix a nonempty $W$ and values of $v$ of this support. If
$i\notin S$, the second equation determines $u_i$. For
$i\in S$ the coordinate $u_i$ is free, and the equation
imposes one linear condition on row $i$ of $\gamma$ unless
$W=\{i\}$. The active conditions are independent, since the
rows are disjoint. This rank calculation over a splitting
field also computes the rank over $\mathbf F_Q$. Indeed the
spaces cut out by the stable row and vertex sets descend and
the linear map is defined on them over the ground field for
the fixed rational $v$. Thus for each $\lambda$ vanishing on
$W$ the number of choices of $(\gamma,u)$ is
$Q^{n(n-1)+\mathbf1_{\{|W|=1\}}}$, independently of the
remaining zeros of $\lambda$. There are $Q^{n-|W|}$ choices
of $\lambda$ and $\prod_{j:\,O_j\subset W}(Q^{f_j}-1)$
choices of $v$, where $O_j$ is orbit $j$. After division
by $Q^{n^2}$, summing over nonempty $W$ gives
$\prod_j(2-Q^{-f_j})-1$ before the extra factor of $Q$ at
singletons. Only the $h$ fixed vertices produce this extra
term. This proves \eqref{an15:exact}.

Over an algebraic closure each set of indices is available.
For $W=\varnothing$ the stratum for each $S$ has dimension
$n^2$. For nonempty $W\subseteq S$ the dimension is
\[
 |W|+n-|S|+n(n-1)+\mathbf1_{\{|W|=1\}}.
\]
Indeed one solves the independent linear conditions just
counted using a chosen nonzero coordinate in each active row.
The maximum is $n^2+1$, attained exactly when $S=W$ is a
singleton. Subtracting from $n^2+2n$ proves the geometric
claim in every characteristic.

The second site always gives $2n$ slices. If there is a
fixed vertex $i$, choose two complementary lists of slices.
Take the $n-1$ second-site
coordinates $v_j$, $j\ne i$, and the $n-1$ dual output
coordinates paired with the \emph{second} equations in rows
$j\ne i$. On the remaining variables only the two terms
$\lambda_i v_i$ and $\lambda_i u_i$ survive in their
corresponding output coordinates, giving one first-site
slice. The two lists span rational subspaces since the
complement of $i$ is stable. This gives the bound $2n-1$.

For the lower bound use $\operatorname{AR}\le\operatorname{SR}$
\cite[Theorem~1.7]{an15:Lov}. In this order it follows
directly. If a decomposition uses $s_i$ slices singled out
at site $i$, set the corresponding first and second linear
forms to zero. This leaves a proportion at least $Q^{-s_1}$
of first inputs. For each such input, on the restricted
second space the output is in a space of dimension at most
$s_3$. Its zero preimage therefore has relative size at
least $Q^{-s_2-s_3}$ in the entire second space. Apply
\eqref{an15:count}. The slice rank cannot increase on scalar
extension. Take degrees tending to infinity congruent to
one modulo the order of the given Frobenius permutation.
By \eqref{an15:exact} the analytic ranks tend to $2n-1$
if $h>0$ and to $2n$ otherwise. This proves both reverse
bounds.
\end{proof}

\subsection{All extension patterns and their Galois analogue}
The indicator of having no fixed vertex can be used repeatedly.
In the construction it is important to form a single graph
on the entire vertex set for each indicator. Using a direct
sum on its separate orbits would count the orbits separately.

\begin{thm}[Realization of every admissible pattern]\label{an15:inverse}
Let $G$ be the group of a finite Galois extension of a finite
field or number field $k$. On the cyclic subgroups $C$ of
$G$ let $D(C)$ be any nonnegative integer function, invariant
under conjugation, increasing in the weak sense under
inclusion and zero on the trivial group. There exists a
trilinear form $T$ over $k$ of geometric rank $g$ with the
following properties. Over a finite field use the given
Frobenius $\sigma$. Over a number field use $\sigma_v$ at
each place outside a fixed finite set and reduce $T$ there.
Writing $\sigma$ in both cases for this permutation and
$Q$ for the cardinality after extension of degree $m$, one has
\begin{align*}
 \operatorname{SR}_{\mathbf F_Q}(T)&=g+D(\langle\sigma^m\rangle),\\
 \operatorname{AR}_{\mathbf F_Q}(T)&=g+D(\langle\sigma^m\rangle)
                                         +O_T(1/\log Q).
\end{align*}
The geometric slice rank is $g$. In the number-field case
the form can be taken integral. If $k=\mathbf F_q$, for
any $N\ge1$ and any nonnegative integer function $\delta$
of $\gcd(m,N)$ vanishing at $N$ and nonincreasing along
divisibility, one can obtain the jump $\delta(m)$ for every
$m$. The analytic part is Tomar's answer to Question~17.5
of \cite{an15:Ganz} \cite[Theorem~1.4]{r18:tomar}.
\end{thm}
\begin{proof}
Put $b=\max D$. For $j=1,\ldots,b$ let
$\mathcal C_j=\{C:D(C)<j\}$. This family contains the trivial
group and is closed under conjugation and passage to subgroups.
Take one representative $H$ of each conjugacy class of maximal
members of $\mathcal C_j$ and put
$\Omega_j=\coprod_H G/H$, with left translation. A cyclic
subgroup $C$ fixes a vertex of $\Omega_j$ exactly when
$C\subseteq xHx^{-1}$ for some such $H$ and $x\in G$,
equivalently when $C\in\mathcal C_j$. Thus
\[
        D(C)=\sum_{j=1}^b\mathbf1_{\{\Omega_j^C=\varnothing\}} .
\]
Use the direct sum of the $T_{\Omega_j}$ with independent
variables. If $b=0$ one may take a single nonzero scalar
trilinear form instead. The construction descends over $k$
as above. Over a number field clear denominators once in
chosen $k$-bases. The finitely many basis-change matrices to
the split description and their inverses reduce outside a
fixed finite set, as do their Galois permutation identities.
Hence the same description applies with the residue Frobenius.
Scaling by the clearing scalar is harmless away from its
prime divisors.

For direct sums the zero sets are products, so geometric
and analytic ranks add. By Lemma~\ref{an15:graphlem} this
gives $g=\sum_j(2|\Omega_j|-1)$ when $b>0$, and the analytic
assertion follows at once. Slice decompositions of the
summands give the stated upper bound for slice rank.
For a fixed $Q$ apply the analytic lower bound on further
extensions of degrees congruent to one modulo the order of
$\sigma^m$. The sum of the analytic ranks tends to precisely
this upper bound. This avoids any assumption of slice-rank
additivity. After splitting the same slice upper bound is
$g$. Over an algebraically closed field, the same restriction
to first and second subspaces as in the proof of
Lemma~\ref{an15:graphlem} gives a zero locus of codimension
at most $s_1+s_2+s_3$, by the dimension inequality for the
remaining $s_3$ equations. Thus geometric rank bounds slice
rank from below, also in characteristic zero.

Finally take the cyclic degree-$N$ extension of $\mathbf F_q$
with generator $\sigma$. The rule
$D(\langle\sigma^m\rangle)=\delta(m)$ is well-defined precisely
because the subgroup is determined by the gcd. The divisibility
condition gives the required direction under inclusion, proving
the last assertion.
\end{proof}

For example a single orbit of length $N>1$ gives exactly
$\mathbf1_{\{N\nmid m\}}$ for the jump, even for composite
$N$. The leading ranks are $2N-1$ and $2N$. To get
$\mathbf1_{\{2\nmid m,\ 3\nmid m\}}$, use the complete graph
on two orbits of lengths two and three, including the edges
between the two orbits. The two jumps then never add up to two.

\subsection{Slice rank and the inverse distribution over rational primes}
The next result gives an arithmetic classification at the level
of distributions. By a distribution of an integer-valued jump
over the primes we mean the natural densities of its values.
For analytic rank we use the nearest integer to the analytic
rank minus the characteristic-zero geometric rank. The choice
at ties is immaterial by \eqref{an15:ar}. For slice rank we
subtract the slice rank over the algebraic closure in
characteristic zero. All assertions are unchanged by deletion
of finitely many primes.

\begin{lem}\label{an15:sr}
For an arbitrary tensor of fixed order over a number field, the
slice-rank jump at all but finitely many places, simultaneously
over all residue extensions, has the form
$D(\langle\sigma_v^m\rangle)$ in Theorem~\ref{an15:inverse}
for some finite Galois extension. The same statement on
extensions of a finite ground field holds for all sufficiently
large degrees. The group and the jump function for slice rank
may differ from those for analytic rank.
\end{lem}
\begin{proof}
For each integer $s$ from zero to the smallest side, use the
finite disjoint union of the parameter spaces of ordered
slice decompositions of length $s$, with all choices of the
site for each slice. The parameters are vectors and complementary
arrays. Equating the sum to the given tensor is a finite list
of polynomial equations, and zero terms allow shorter
decompositions. A rational point is therefore equivalent to
slice rank at most $s$ over that field. Apply the same chart
construction and specialization as for Theorem~\ref{an15:prime}
to each of these finitely many varieties, using a common
splitting field. An empty geometric locus stays empty outside
finitely many primes by the unit ideal argument. For sufficiently
large fields a nonempty piece stable under Frobenius has a
point by Lang--Weil, uniformly in this finite list. The converse
holds at every field where the partition is valid. Over a given
finite base field use the same argument without specialization.
Consequently the rank is the smallest $s$ with a fixed label in
that list. The identity gives the geometric minimum and passing
to a larger subgroup can only increase this minimum.
\end{proof}

The class function on Frobenius elements gives a distribution on primes. The inverse problem is to prescribe that distribution.

\begin{thm}[All prime distributions of jumps]\label{an15:law}
A probability distribution on the integers occurs for the
analytic-rank jump of an integral trilinear form at rational
primes if and only if it has finite support in $\Z_{\ge0}$,
rational masses and positive mass at zero. The same conditions
are necessary and sufficient for slice rank. Every such
distribution is attained by a single integral trilinear
form with the two jumps equal at every sufficiently large
prime. An abelian Galois extension of $\Q$ suffices.
\end{thm}
\begin{proof}
Necessity follows from Theorem~\ref{an15:prime},
Lemma~\ref{an15:sr} and Chebotarev, since the identity contributes
positive mass at zero. For sufficiency write the values of
positive mass as $0=d_0<\cdots<d_r$ and the corresponding
masses as $\rho_i$. Write a common denominator as $2^b m$
with $m$ odd. Take a sufficiently large $a\ge b$ and put
\[
        G=(\Z/2)^a\times\Z/m,\qquad
        N_i=2^a m\rho_i .
\]
Assign value zero to all $m$ elements with first coordinate
zero, and put $M_i=N_i-m\mathbf1_{\{i=0\}}$.
For large enough $a$ each $M_i$ is at least $m^2$.
If $m=1$ distribute these remaining counts arbitrarily on the
nonzero elements. Their cyclic subgroups have order two, so
there are no further constraints.

Suppose $m>1$. Each nonzero first coordinate $e$ gives one
row of $m$ elements. We shall assign a value $x(e)$ at
$(e,0)$ and a common value $y(e)\ge x(e)$ to the other $m-1$
elements of that row. This guarantees monotonicity under
cyclic subgroup inclusion. Indeed every subgroup generated
in that row contains $(e,0)$ by multiplication by $m$, and
any nonzero first coordinate in the subgroup is $e$.
Put
\[
 C_j=\sum_{i=0}^j M_i,\qquad
 Y_j=\lfloor C_j/m\rfloor,\qquad X_j=C_j-(m-1)Y_j.
\]
We have $X_j\ge Y_j$ and $X_r=Y_r=2^a-1$.
Both lists are nondecreasing, since
$X_j=Y_j+(C_j\bmod m)$ and $Y_j-Y_{j-1}\ge m$.
Make two increasing lists of values from the $d_i$ with
cumulative counts $X_j$ and $Y_j$ respectively. Pair entries
of the same position. Then $x(e)\le y(e)$ in each row,
and the cumulative number assigned at most $d_j$ on these
rows is $X_j+(m-1)Y_j=C_j$, as required.
The value assigned to an element depends only on its cyclic
subgroup. This gives the function $D$ of
Theorem~\ref{an15:inverse}.

To realize $G$, take the compositum of $a$ quadratic fields
obtained by adjoining square roots of distinct rational primes.
The degree is $2^a$ by independence of their square classes.
For clarity, at each step an element of the earlier field
whose square is rational is an eigenvector for its independent
sign changes. In the basis of square-free products of the
previous square roots each character occurs once. A new
prime cannot represent one of these rational square classes
by its valuation. This proves the degree claim inductively.
For $m>1$ use a prime $l\equiv1\bmod m$ and the cyclic
degree-$m$ subfield of $\Q(\zeta_l)$. Existence of $l$
also follows by applying Chebotarev to $\Q(\zeta_m)$.
The degrees are coprime, so the Galois group of the
compositum is $G$. Apply Theorem~\ref{an15:inverse} and
Chebotarev to finish.
\end{proof}

These results concern jumps of fixed tensors, in contrast to
the varying formats in Corollary~\mbox{17.3~\cite{companion3}}. For example,
a probability $1/6$ of zero jump and $5/6$ of a jump of one
already occurs using a six-cycle in a cyclic extension of
degree six. The fixed-vertex condition for its regular action
is complete splitting. The leading term in the prime count
then distinguishes complete splitting even if one records
only a slice rank.

\subsection{Identical local prices and different prime densities}
The Galois action retained by the preceding counts can disappear
from the graded price comparison, even if every degree of every
power is kept. To make this precise compare a form obtained
from Theorem~\ref{an15:inverse} over $\Q$ with the form obtained
from exactly the same graphs by using a trivial action on all
their vertices. Use the nonconstant case, so at least one graph
is present. Denote the descended and the split forms by $T$ and
$T'$, respectively. Clear denominators once as in that theorem.
Grade the first site by giving $\lambda_i$ degree zero and
$\gamma_{ij}$ degree one, the second by giving $v_i$ degree
zero and $u_i$ degree one, and the third by giving the dual
coordinates of the first and second output rows degrees zero
and minus one, respectively. All these degrees descend and the
crossings here are ordinary.

\begin{thm}[A limitation of the selected laws]\label{an15:blind}
Fix a triangle. There is a single family of laws over $\Q$
satisfying the uncorrected comparison and coupling of
Theorem~\mbox{16.10~\cite{companion3}}, common to all tensors on the fixed
sites, for which the following holds. For every prime outside
a finite set, at each fixed scale almost surely, the local prices
of all corresponding occupied graded blocks of all powers of
$T,T'$ are equal to each other and to their geometric prices.
The ordinary powers have the same property. Consequently, all
their local normalized losses vanish at all prescribed means
and also at first order. Yet $T$ realizes the prescribed
distribution of jumps of Theorem~\ref{an15:law}, while $T'$
has zero jumps. This conclusion holds for every choice of
distribution in that theorem with positive mass off zero.
\end{thm}
\begin{proof}
Work first over a common number field $L$ splitting the graphs.
A split graph has tight support in its coordinate bases. In
fact take formal weights $a_i,b_i,c_i$ for $\lambda_i,v_i,u_i$
respectively, assigning independent variables also across
summands. Give the two dual output letters at $i$ weights
$-a_i-b_i$ and $-a_i-c_i$, and $\gamma_{ij}$ weight
$a_i+c_i-b_j$. All supported triples have total weight zero.
Within each site different letters have different weight
polynomials. Avoid the finitely many equality hyperplanes
by specializing to integers, for instance successive powers
of a sufficiently large integer. These weights witness
tightness and are separate from the grading above. Radix
encoding as in Theorem~\mbox{16.13~\cite{companion3}} preserves tightness
under powers and projecting to a degree only deletes entries.

Take the laws of Theorem~\mbox{16.13~\cite{companion3}} over $L$.
Each unscaled split block $B$ has every supported coefficient
equal to one. With scalar blocks for the tight weights
choose a support distribution maximizing the weighted sum
of marginal entropies. This passes \mbox{(16.9)~\cite{companion3}} by the
support upper bound. The right side of the first inequality
of \mbox{(16.10)~\cite{companion3}} is zero. Since $B$ is integral,
each local expected loss before removal of content is
nonnegative. Thus $d_v(B)=0$ at every finite place. With
the neutral grading on $B$, Theorem~\mbox{16.10~\cite{companion3}} gives
\[
 0\le\mathbb E_v[(H_b(B)-P_{v,t}(B))/t]\le d_v(B)=0
        \qquad(t>0).
\]
The random variable itself is nonnegative, hence zero almost
surely. This applies also without the block projection.
At any fixed scale take the intersection of countably many
full-measure events for the powers and blocks. The ordinary
prices are then equal on each block, so the profiles agree
at every mean by their defining suprema.

At every finite place outside the primes dividing the
denominators of the splitting maps, their inverses or
the clearing scalars, the two integral models differ from
the unscaled split model by invertible integral changes of
bases and unit scalars. These changes preserve the grading.
At each such place the prices agree by monotonicity in
both directions, and each nonzero block has local maximum
norm one. In particular all finite roofs there vanish.

Finally, at a rational prime $p$, choose one place $v$ of
$L$ above $p$ with probability $[L_v:\Q_p]/[L:\Q]$, once
for the whole path, and restrict its prices to rational
arrays. The geometric price is independent of the embedding.
The normalized local absolute value on $\Q$ is the same at
all these places. Every pointwise price rule is preserved,
and summing these expectations gives exactly the number-field
bound on rational arrays. The supermartingale inequalities
remain valid by conditioning first on the chosen place and its
full past, then on the smaller rational past. The same finite
mixture preserves the first-order $L^1$ limits. Equality at
fixed scales for all blocks therefore gives equality at
first order as well. No assertion of a single almost sure
event for all uncountably many scales is needed.

For the split comparison all vertices are fixed at every
good prime. Equations~\eqref{an15:exact} and~\eqref{an15:slices}
give zero jumps. For $T$ the densities are those of
Theorem~\ref{an15:law}.
\end{proof}

The conclusion concerns the specified prices and the data at
almost all primes. The splitting field, the descent matrices
and the rational tensor coefficients contain additional
information. A method retaining that information is not
excluded by this example.

\section{Independent variation of analytic rank and slice rank}\label{r18:ganzsec}

The two jumps can agree on every extension, as in
Theorem~\ref{an15:inverse}. We now show that one can also choose
them independently. Here independence means freedom to prescribe
two functions on the same group. Their statistical dependence at
primes can be arbitrary subject to a joint atom at zero. A
preliminary observation separates two alternatives in
Ganz's Question~17.6 \cite{an15:Ganz}.

\subsection{Why the three two-slot ranks do not suffice}

For sites $X,Y,Z$ of a trilinear form, write $s_{XY}$ for the
least number of slices needed if only the first two sites may be
singled out, and similarly for the other two pairs.

\begin{prop}[Identical numerical data, different rational components]
\label{r18:ganzslots}
Over every finite field and for every $n\ge2$, all permutation
forms $T_\Omega$ of \eqref{an15:graph} with $|\Omega|=n$ have
the same format, geometric rank $2n-1$, and three two-slot ranks
$(2n,2n,2n)$ over every finite extension. There is a rational
top component exactly when Frobenius fixes a vertex. Thus even with
format and geometric rank supplied, the three numbers do not decide
the question.
\end{prop}
\begin{proof}
We recall the descent argument of \cite[Theorem~12.1 and
Remark~12.2]{an15:Ganz}. For $U\subseteq X$ a linear subspace let
$L(U)\subseteq Y^*$ be the span of all $T(u,-,z)$ for $u\in U$,
$z\in Z$. Then
\[
 s_{XY}=\dim X-\max_U(\dim U-\dim L(U)).
\]
Indeed a cover is equivalent to vanishing on $U\times V\times Z$
with cost $\operatorname{codim} U+\operatorname{codim} V$,
and the largest admissible $V$ is the annihilator of $L(U)$.
The function maximized is supermodular since $L$ preserves sums
and sends intersections into intersections. Over the algebraic
closure the largest maximizer therefore exists by taking sums.
It is Frobenius stable and descends, for example by uniqueness of
its reduced row echelon basis. Thus each two-slot rank is invariant
under scalar extension to the algebraic closure.

For a single cycle of length $n$, Lemma~\ref{an15:graphlem}
gives ordinary slice rank $2n$. Each two-slot rank is at least
that large and each allowed pair contains a site of size $2n$.
All the forms become isomorphic over the algebraic closure. Finally
the top strata in the same lemma are the singleton choices
$S=W=\{i\}$. Each is irreducible by solving its independent equations
over a product of tori and affine spaces. Their closures are distinct
and Frobenius acts on them as on the vertices. Compare a single cycle
with the split action.
\end{proof}

\subsection{Two constructions with complementary behaviour}

For a Frobenius permutation of an $n$-element set $\Omega$, put
$\epsilon=1$ if it has no fixed vertex and $\epsilon=0$ otherwise.
Write $x\times u$ for the three signed two-by-two minors of the
matrix with columns $x,u$, ordered as the usual cross product.
These formulas also apply in characteristic two. A vector equation
below denotes a bilinear map paired with an arbitrary dual output.
All auxiliary coordinates on different vertices or ordered pairs
are independent unless explicitly shared. The permutation actions
descend by the argument preceding Lemma~\ref{an15:graphlem}.

\begin{lem}[Separating the jumps]\label{r18:ganzblocks}
There are trilinear forms $A_\Omega,S_\Omega$ with the following
ranks, where $\overline{\rm SR}$ is slice rank over an algebraic
closure and $a$ denotes the leading integer in analytic rank over
$\mathbf F_Q$, with error $O_n(1/\log Q)$.
\[
\begin{array}{c|cccc}
 & {\rm GR}&a&\overline{\rm SR}&{\rm SR}_{\mathbf F_Q}\\ \hline
 A_\Omega &4n-1&4n-1+\epsilon&4n&4n\\
 S_\Omega &2n+2&2n+2&2n+2&2n+2+\epsilon
\end{array}
\]
These formulas hold on every finite extension using its own
Frobenius. The geometric columns hold in characteristic zero as well.
\end{lem}
\begin{proof}
We first explain the elementary ingredient. The trilinear
determinant on three copies of a three-dimensional space has slice
rank three. A slice cover of cost at most two would force vanishing
on three subspaces of total codimension at most two. In order of
increasing dimension these have dimensions at least $1,2,3$,
so one can choose independent vectors in sequence. This gives a
contradiction. The zero condition $x\times u=0$ has codimension
two. For $u\ne0$ one has $x\in\langle u\rangle$, while $u=0$
gives a smaller stratum. Its probability over $\mathbf F_Q$ is
$Q^{-2}(1+Q^{-1}-Q^{-3})$.

For $A_\Omega$ take scalar coordinates $\alpha_i$ and triples
$x_i,\gamma_{ij}$ at the first site, scalar coordinates $v_i$ and
triples $u_i$ at the second, with outputs
\[
 \left(\alpha_i v_i,\quad x_i\times u_i+\alpha_i u_i+
                   \sum_{j\ne i}\gamma_{ij}v_j\right)_{i\in\Omega}.
\]
Let $W$ be the support of $v$. First take $W=\varnothing$.
At each vertex the condition $v_i=0$ costs one dimension.
The equation $x_i\times u_i+\alpha_i u_i=0$ costs three.
Indeed for fixed $u_i\ne0$ the image of $x_i\mapsto x_i\times u_i$
is $u_i^\perp$ for the standard dot product. Adding the column
$u_i$ gives rank three off the isotropic cone and rank two on
its nonzero part. That cone has dimension two even if its
equation is a square. The case $u_i=0$ alone already costs three.
Over any field of size $R$, the probability of this vector
equation is between $R^{-3}$ and $4R^{-3}$, using the bound
$2R^2$ for the number of zeros of a nonzero quadratic in three
variables. On an orbit of size $f$ take $R=Q^f$.

When $|W|\ge2$, every vector equation is freely solvable in a
separate row of edge coefficients at cost three, and the scalar
conditions cost $n$ in all, one zero among $v_i,\alpha_i$
prescribed at each vertex. For $W=\{i\}$ the same holds except
in row $i$, where the vector equation reduces to $x_i\times u_i=0$
and saves one. For every stable support these costs compute the
exponents of the probabilities as well. A required nonzero
coordinate on an orbit contributes a factor $1-Q^{-f}$, and
the surjective row maps have the same rank after descent.
Thus the least cost is $4n-1$ geometrically and $4n-1+\epsilon$
on stable supports, with leading factors bounded above and
below by positive constants depending only on $n$.

The second site gives the slice upper bound $4n$. Over the
algebraic closure set the edge variables to zero and replace
$\alpha_i$ by $t\alpha_i$, $v_i$ by $t^{-1}v_i$ for $t\ne0$.
At $t=0$ the resulting polynomial family is a direct sum of
$n$ determinants and $n$ nonzero scalars, of slice rank $4n$
by Gowers's additivity theorem \cite{r18:gowers}. Slice rank
at most $s$ is closed over the algebraic closure. Indeed for
each allocation of $s$ slices, vanishing on a product of
subspaces of the indicated codimensions is closed incidence
over projective Grassmannians, and one takes a finite union
of the closed images. This proves the lower bound in all fields.

For $S_\Omega$ keep \eqref{an15:graph}, adding one shared output
of dimension three
\[
 x\times u+\sum_{i\in\Omega}\eta_i v_i .
\]
Here $x,\eta_i$ are new triples at the first site and $u$ is
a new triple at the second. If $W=\varnothing$ then the old
cost $2n$ increases by two. Otherwise it increases by three
since the new edge variables give a surjection. The old cost
was $2n-1$ for singleton support and $2n$ for larger supports,
by the count in Lemma~\ref{an15:graphlem}. Thus $2n+2$ is
always attained, already at empty support, both geometrically
and on rational points to leading order. For slice rank the
additional output gives at most three more slices. Setting all
$\eta_i$ to zero gives a direct sum with a determinant, so
\cite{r18:gowers} gives the matching lower bound. Apply
Lemma~\ref{an15:graphlem} and the split case of
Theorem~\ref{an15:inverse}.
\end{proof}

\subsection{A joint inverse theorem}

Call a function on cyclic subgroups admissible when it satisfies
the conditions of Theorem~\ref{an15:inverse}. The analytic jump
is measured from geometric rank, the slice jump from geometric
slice rank. These baselines need not agree.

\begin{thm}[Independent prescription on a common group]\label{r18:ganzjoint}
For any finite Galois extension of a finite field or number field
and any two admissible functions $D_A,D_S$ on its group, a single
trilinear form realizes the analytic jump $D_A$ and the slice
jump $D_S$ on $\langle\sigma^m\rangle$ for every residue extension
degree $m$. Here $\sigma$ is the ground Frobenius over a finite
field, or a Frobenius at a good prime outside a fixed finite set
over a number field. The slice assertion is exact, the analytic
assertion concerns the leading integer with uniform error
$O_T(1/\log Q)$ for the rank itself. An integral model is possible.
Conversely any given form gives two such functions on a common
group for sufficiently large residue cardinalities.
\end{thm}
\begin{proof}
Use the threshold sets $\Omega_j$ of Theorem~\ref{an15:inverse}
separately for $D_A$ and $D_S$. Take the direct sum of the
$A_{\Omega_j}$ for the former and the $S_{\Omega_j}$ for the latter.
Geometric rank and analytic rank add by products of zero loci
and probabilities. Both slice ranks add by \cite{r18:gowers}.
Lemma~\ref{r18:ganzblocks} gives the two sums of indicators.
A scalar summand may be added to avoid an empty sum. Clearing
denominators and specializing the permutation coordinates works
as in Theorem~\ref{an15:inverse}. For necessity, take a common
splitting field in Theorem~\ref{an15:prime} and Lemma~\ref{an15:sr},
or the common period of the two permutations over a finite field.
\end{proof}

In particular one may prescribe two unrelated divisibility
patterns on a common period. The following distribution statement
also allows incomparable nonzero vectors in the support.

\begin{cor}[All joint prime laws]\label{r18:ganzlaws}
For any $r\ge1$ the joint laws at rational primes of the $2r$
analytic and slice jumps of $r$ integral trilinear forms are
exactly the finitely supported rational probability measures on
$\Z_{\ge0}^{2r}$ with positive mass at the zero vector. One
abelian extension suffices. The same classification holds over
any fixed number field, counting its prime ideals by norm.
\end{cor}
\begin{proof}
The common-group description and Chebotarev give necessity,
since the identity maps to zero. For sufficiency write a common
denominator as $2^b m$, $m$ odd. Use
$G=(\Z/2)^a\times\Z/m$ for sufficiently large $a\ge b$.
The target counts are $N_z=2^a m\rho_z$ for masses $\rho_z$.
Give the entire row with first coordinate zero the zero vector.
If $m=1$, assign all remaining vectors arbitrarily with the
required counts.

For $m>1$ and each nonzero support vector $z$, choose
$0\le c_z<m$ with $(m-1)c_z\equiv N_z\bmod m$.
Use $c_z$ distinct rows with $z$ everywhere except at second
coordinate zero, which receives the zero vector. Use a further
$(N_z-(m-1)c_z)/m$ full rows of $z$. These counts are nonnegative
for large $a$, and $N_0\ge m+\sum_{z\ne0} c_z$, so disjoint rows
suffice. Fill the unused rows by zero. Taking a multiple of an
element either preserves its first coordinate or sends it to
zero, and a zero second coordinate stays zero. Thus values can
only decrease coordinatewise, as required for admissibility.
Apply Theorem~\ref{r18:ganzjoint} to the coordinate pairs.

For a number field $K$, choose distinct odd rational primes
unramified in $K$. Their square classes in $K$ are independent
by valuations, giving the elementary abelian factor as in
Theorem~\ref{an15:law}. For $m>1$ choose a further unramified
prime $\ell\equiv1\bmod m$. The cyclic degree-$m$ subfield
of $\Q(\zeta_\ell)$ intersects $K$ trivially because every
nontrivial subextension is ramified at $\ell$ by total
ramification. Its base change gives the other factor, disjoint
by coprimality. Chebotarev yields the claimed law.
\end{proof}

\subsection{The smallest difference of geometric baselines}

Holding the two jump functions fixed gives an additional numerical
question. How far apart must the geometric ranks of the same form
be? The pointwise obstruction coming from analytic rank is sharp.

\begin{thm}[Sharp baseline difference]\label{r18:ganzgap}
In the setting of Theorem~\ref{r18:ganzjoint}, fix admissible
$D_A,D_S$ on the cyclic subgroups $C$ of $G$. An integer $h$
occurs as $\overline{\rm SR}(T)-{\rm GR}(T)$ for a realization
of these two jumps if and only if
\[
                 h\ \ge\ \max_C \big(D_A(C)-D_S(C)\big).
\]
For each such $h$ every sufficiently large integer is possible
as $\mathrm{GR}(T)$, keeping the difference equal to $h$.
For a prescribed joint prime law the least difference in each
coordinate pair is the maximum of the corresponding analytic
minus slice jump on the support. These minima can be attained
simultaneously.
\end{thm}
\begin{proof}
For necessity take a sequence of growing finite fields whose
Frobenius elements generate subgroups conjugate to $C$. Over
a finite base take extension degrees in a fixed residue class,
and over a number field use Chebotarev on a generator. Pass
to the limit in the inequality of analytic and slice ranks
in the proof of Lemma~\ref{an15:graphlem}. This gives
$\mathrm{GR}(T)+D_A(C)\le\overline{\rm SR}(T)+D_S(C)$.
The maximum is nonnegative by the trivial subgroup.

The essential construction joins two nested indicator functions.
Let $\Omega,\Lambda$ be nonempty permutation sets of sizes $n,m$,
and write $\epsilon_\Omega(C),\epsilon_\Lambda(C)$ for the
indicators that $C$ fixes no vertex. Assume
$\epsilon_\Lambda\le\epsilon_\Omega$. Take the equations
of $T_\Omega$ in \eqref{an15:graph}, and add all $4m$ outputs
of $A_\Lambda$ in Lemma~\ref{r18:ganzblocks} on disjoint
variables, modifying the latter vector of outputs to
\[
                A_\Lambda(x',y')+\sum_{i\in\Omega}\xi_i v_i .
\]
Here $A_\Lambda(x',y')$ denotes its bilinear map, and each
$\xi_i$ is a fresh first-site variable in its output space.
The group permutes the indices and acts on the output as
before, so the added map descends. Put $g=4m-1$.

When $W=\{i:v_i\ne0\}$ is empty, the leading codimension in
the count of rational zeros is $2n+g+\epsilon_\Lambda$.
When $W$ is nonempty, the extra output costs precisely $g+1$,
since the map on the new variables is surjective after splitting
and hence before splitting. The least cost on nonempty stable
supports is therefore $2n+g+\epsilon_\Omega$. Indeed a fixed
vertex permits a singleton, and in the absence of fixed vertices
the whole vertex set supplies a stable support of size at least
two. The same upper and lower constants for the counts as in
Lemma~\ref{r18:ganzblocks} apply up to factors depending only
on the two set sizes. Taking the minimum gives
$2n+g+\epsilon_\Lambda$. The geometric codimension is $2n+g$
by the identical dimension count on split coordinates.

Setting all $\xi_i=0$ gives a direct sum. By slice additivity
\cite{r18:gowers} its slice rank is
$(2n-1+\epsilon_\Omega)+(g+1)$. This is also an upper bound
for the modified form, since all added outputs together still
need at most $g+1$ output slices. Thus the two geometric
baselines agree and the jumps are
$(\epsilon_\Lambda,\epsilon_\Omega)$.

Now decompose $D_A,D_S$ into their successive threshold
indicators as in Theorem~\ref{an15:inverse}. Use the single
blocks $A_\Lambda$ for the first $\min(h,\max D_A)$ analytic
levels. Each contributes one to the difference. For every
remaining analytic level $i>h$, couple it with slice level
$i-h$ by the preceding construction. This is possible since
$D_A(C)\ge i$ implies $D_S(C)\ge i-h$. Use $S_\Omega$ for
all unpaired slice levels. Take the direct sum of all blocks.
If $h>\max D_A$, add $h-\max D_A$ determinants on triples.
Each contributes one to the difference and no jump by
Lemma~\ref{r18:ganzblocks}. Finally, nonzero scalar summands
increase both baselines one unit at a time without changing
the jumps. All sums have the same specialization properties
as in Theorem~\ref{r18:ganzjoint}.

For laws, apply the construction to the functions on the
common group used in Corollary~\ref{r18:ganzlaws}. Every
element gives a vector in the prescribed support, and every
support vector occurs. The necessary inequality on each
positive-density class gives the reverse bound.
\end{proof}

\section{Sharp cube sizes at fixed baselines}\label{r19:formats}
A trilinear form with slice rank $d$ over a residue field needs
at least $d$ coordinates at each site. We now attain this elementary
bound for three different jump mechanisms. For a fixed-point
indicator on $n$ letters the first side of \eqref{an15:graph}
can be reduced from $n^2$ to $2n$, without enlarging the other
two sides. There are similar reductions for the blocks of
Lemma~\ref{r18:ganzblocks}, including when the field is binary.

We distinguish three optimization problems. The first asks for
the smallest format of any failure of a numerical test. The second
fixes both geometric baselines and the two jump functions. The
third allows the baselines to vary. The distinction is essential
even for a single indicator.

\subsection{The least format for a failure of the three-number test}
The size obstruction already appears in the work of Ganz.
The low-rank classification of Tomar gives more information about
which jumps can occur at that threshold.

\begin{cor}[The first ambiguous format]\label{r19:formatsfirst}
The componentwise least format of two trilinear forms over a
finite field with identical geometric rank and identical three
two-slot ranks, but different answers to the rationality question
of Proposition~\ref{r18:ganzslots}, is $(4,4,4)$. At this format
the form without a rational top component is unique up to changes
of basis. Its analytic and slice jumps are both the indicator of
odd extension degree. Any nonconstant analytic jump different from
this indicator, or this indicator with a different slice jump,
requires all three sides to be at least five.
\end{cor}
\begin{proof}
Ganz \cite[Theorem~11.3 and Corollary~11.4]{an15:Ganz} proves
the lower bound for oscillation and gives the example in the
least format. Proposition~\ref{r18:ganzslots} applied to the
split pair and the transposed pair gives the required ambiguity.
If the smallest side is four, lack of a rational top component
forces geometric rank three, by the same result of Ganz.
Tomar \cite[Theorem~1.5(2)]{r18:tomarlow} identifies the form
with the quadratic example of Ganz, up to zero padding.
Lemma~\ref{an15:graphlem} gives both jumps. Padding changes
neither. A nonconstant analytic jump excludes a rational top
component by Theorem~\ref{an15:test} and the point count.
\end{proof}

\subsection{Data for a compressed graph}
Work over a finite field or a number field $k$, with a splitting
extension as in Theorem~\ref{an15:inverse}. Let $\Omega$ be a
permutation set of size $n\ge2$ and write $\epsilon_\Omega(C)$
for the indicator that the cyclic subgroup $C$ fixes no vertex.
Over a finite field assume the orbits have distinct lengths and
none is a singleton. This holds for every nonempty level of a
nonzero jump in Theorem~\ref{an15:inverse}: the Galois group is
cyclic with a unique subgroup of each index, and its full group
does not belong to the complementary lower set at that level.
Over a number
field there is no such restriction. All parameters in split
coordinates will be equivariant for the Galois action. As in
\eqref{an15:graph}, this gives forms over $k$.

We need two lists. Take $c_i$ pairwise distinct. Take $b_i$
such that no three are equal and
\[
                       1+b_i+b_j\ne0\qquad(i\ne j).
\]
Over an infinite ground field these are nonempty open conditions
on the space of lists, by passage to split coordinates and density.
Over $\mathbf F_q$ use a full-degree element and its conjugates
for the $c_i$ on each orbit. For $b_i$ use zero on an orbit of
length two, and on each orbit of length $d\ge3$ use a full-degree
element $b$ having no distinct conjugate $-1-b$. Indeed any such
conjugate would come from the unique involution of the cyclic
group of order $d$, so this only excludes at most $q^{d/2}$
elements for even $d$. There are at most
$\sum_{j=1}^{\lfloor d/2\rfloor}q^j$ elements of smaller degree,
and for even $d\ge4$ this sum plus $q^{d/2}$ is less than $q^d$.
Two elements on distinct orbits of different lengths cannot
sum to $-1$, since then they would generate the same field.
In applying this observation the value zero used on a two-cycle
has degree one and occurs on no other orbit.

Write $a$ for the leading integer in analytic rank over a residue
field of cardinality $Q$, with error $O(1/\log Q)$, and write
$s$ for the exact slice rank there. Geometric slice rank is
denoted by $\bar s$ and geometric rank by $g$. As before the
permutation used in a count is the actual Frobenius on the given
field, including after any residue extension. For a number field
we discard finitely many primes to preserve all parameter
inequalities and the descent data. We call the exponent $e$ of a
probability between positive constant multiples of $Q^{-e}$ its
cost. Constants may depend on the fixed format. In a dimension
calculation cost means geometric codimension.

\begin{thm}[Three indicator blocks in cubes]\label{r19:formatscube}
Under these conditions the following data are attainable by
trilinear forms with the same dimension $d$ at all three sites.
Write $\epsilon=\epsilon_\Omega(\langle\sigma\rangle)$ for the
Frobenius in the field of evaluation.
\[
\begin{array}{c|ccccc}
 \text{block}&d&g&a&\bar s&s\\ \hline
 P_\Omega&2n&2n-1&2n-1+\epsilon&2n-1&2n-1+\epsilon\\
 U_\Omega&4n&4n-1&4n-1+\epsilon&4n&4n\\
 V_\Omega&2n+3&2n+2&2n+2&2n+2&2n+2+\epsilon
\end{array}
\]
Each side is least possible for its specified baselines and jumps
whenever $\epsilon$ takes the value one. In the second row
minimality holds even without that assumption.
\end{thm}

\begin{proof}[Proof for the common jump]
Use \eqref{an15:graph}, replacing the independent edge
coordinates by
\[
       \gamma_{ij}=z_i+b_j\sum_{\ell\in\Omega}z_\ell,\qquad i\ne j.
\]
Thus the first site has $2n$ coordinates $(\lambda,z)$.
For $v$ of nonempty support $W$ put $w=|W|$,
$A_i=\sum_{j\ne i}v_j$ and $B_i=\sum_{j\ne i}b_jv_j$.
On rows $i\in W$ the first equations force $\lambda_i=0$
and the second require
\[
                     A_i z_i+B_i\sum_\ell z_\ell=0 .
\]
For $w\ge2$ we claim that a loss of $e$ in row rank costs
at least $e$ in the choice of $v$ on its support. If exactly
$t$ of the $A_i$ on $W$ vanish, with $0<t<w$, the $t$
conditions are independent: a relation gives coefficient sum
zero by looking outside those $t$ positions in $W$, and then
all coefficients vanish. The remaining $w-t$ rows are
independent by looking first at a column with zero $A_i$ and
then at the other columns. If $t=w$, all $v_i$ on $W$ equal
the same nonzero scalar and $w=1$ in the field. Thus $w\ge3$.
At least one $B_i$ is nonzero, since otherwise all the $b_i$
on $W$ would agree. The cost $w-1$ again suffices.

When $t=0$, at most one rank is lost, and the determinant on
the columns of $W$ is
\[
             \prod_i A_i+\sum_i B_i\prod_{j\ne i}A_j
             \qquad (i,j\in W).
\]
For $w=2$ this is $(1+b_i+b_j)v_iv_j$. For $w\ge3$ choose
$i$ such that the other $b_j$ are not all equal. On the
hyperplane $A_i=0$ neither $B_i$ nor any of the other $A_j$
vanishes identically. Hence the determinant is a nonzero
polynomial, proving the claim. The same bounds on numbers of
rational points follow in descended coordinates. A stable set
of zero rows has the same linear codimension after descent.
For the determinant, a nonzero polynomial of degree at most $w$
has at most $wQ^{w-1}$ zeros on the $Q$-grid, even for
coefficients in a splitting field. This follows by induction on
the variables using the univariate root bound.

Fix the zero set $S$ of $\lambda$, necessarily containing $W$.
The zero coordinates of $v$, of $\lambda$, and the determined
$u_i$ outside $S$ cost $n-w+|S|+n-|S|=2n-w$.
The row estimate raises this to at least $2n$ when $w\ge2$,
even discarding all equations on $S\setminus W$. When $w=1$
the row on $W$ vanishes identically and cost $2n-1$ is attained
by $S=W$. For $w=0$ the cost is $2n$, attained for example
with all $\lambda_i\ne0$. Nonzero requirements on an orbit
of length $f$ contribute factors $1-Q^{-f}$, bounded below
by $1/2$. Thus the minimum over stable supports gives the
claimed analytic exponent and the geometric minimum gives
$g=2n-1$. The old slice upper bounds survive restriction at
the first site. The lower bound follows by taking arbitrarily
large extension degrees congruent to one modulo the permutation
order as in Lemma~\ref{an15:graphlem}. Geometrically the lower
bound is $g$ and a split vertex supplies equality.
\end{proof}

\subsection{A rank count and the two separate jumps}
We next compress the two indicators that vary only one of the
ranks. For a column $x$ of length three and a diagonal matrix
$D=\operatorname{diag}(d_1,d_2,d_3)$ put
$L_u x=x\times u+Dx$. Here the dot and cross products use
the same basis as in Lemma~\ref{r18:ganzblocks}.

\begin{lem}[A perturbed alternating matrix]\label{r19:formatsrank}
For $D\ne0$ the equation $L_u x=0$ costs three, both in
dimension and in point counts over arbitrary finite fields.
For any $D$ the same cost holds for $L_u x+\alpha u=0$ with
$\alpha$ a further free scalar. If $D\ne0$ and $d_3=0$, the
latter equation has just one top component and its projection
to the $u$-space is dense.
\end{lem}
\begin{proof}
The determinant is
$d_1d_2d_3+d_1u_1^2+d_2u_2^2+d_3u_3^2$.
For $D\ne0$ the drop from rank three costs at least one.
Rank at most one forces all three principal two-row minors to
vanish, fixing each $u_i^2$ and leaving at most eight points.
Rank zero is impossible. These estimates also bound point
counts by the root bound, and $x=0$ gives the matching lower
bound. Allowing the extra column $u$ cannot decrease row rank,
and three equations cost at most three for each fixed $u$.
When $D=0$ the augmented assertion was proved in
Lemma~\ref{r18:ganzblocks} by separating isotropic vectors.

If $D\ne0$ and $d_3=0$, each geometric factor of the determinant
is a linear form in $u_1,u_2$. None divides the augmented minor
formed from the first two columns and the last column $u$,
whose value at $(0,0,t)$ is $t(d_1d_2+t^2)$. Hence the
augmented rank-two locus has codimension at least two,
and the rank-one locus is finite. The generic kernel bundle
is therefore the only source of a top component.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r19:formatscube} for the analytic jump]
Use the $U_\Omega$ defined by the following bilinear equations
with first variables $(\alpha_i,x_i)$ and second variables
$(v_i,u_i)$, one scalar and one triple at each vertex:
\[
 \alpha_i v_i=0,\qquad
 x_i\times u_i+\alpha_i u_i+D_i(v)x_i=0,\qquad
 D_i(v)=\operatorname{diag}\left(
 \sum_{j\ne i}v_j,\ \sum_{j\ne i}c_j v_j,\ 0\right).
\]
Call $W$ the support of $v$. The zeros of $v$ and the forced
zeros of $\alpha$ cost $n$. Outside $W$ the augmented equation
costs three per vertex. On $W$ the same holds for the unaugmented
equation except where $D_i=0$, in which case the cost is two
by the cross-product computation. On $W$ at most one such
exception is possible. Indeed then $v_i=\sum_jv_j\ne0$ and
$c_i v_i=\sum_jc_jv_j$, determining $i$ by distinctness.
For $|W|\ge2$ this exceptional condition costs at least one
on the $v$-space, since the sum outside $i$ must vanish.
On a singleton the saving of one occurs automatically.
These calculations apply on each orbit of length $f$ with
field size $Q^f$, since for a fixed rational $v$ the equations
at different vertices are separate. The cost is therefore
$4n-1$ on a singleton, and at least $4n$ otherwise, with
$4n$ attained at $W=\varnothing$. This gives $g$ and $a$.

It remains to exclude a geometric slice cover of size $4n-1$.
Over a splitting algebraic closure every top component comes
from a singleton $W=\{i\}$. On this stratum the closure of the
projection to the first site is the hyperplane $\alpha_i=0$,
and to the second site it is the subspace $v_j=0$ for $j\ne i$.
To justify these assertions, fix $v_i\ne0$. Row $i$ is the
irreducible variety of pairs of proportional triples, including
zero vectors, with both projections dominant. Every other row
has nonzero $D_j$ with third entry zero. Its unique top component
projects dominantly to the $u_j$ by Lemma~\ref{r19:formatsrank}.
It also projects dominantly to $(\alpha_j,x_j)$: the linear
system for $u_j$ has matrix $\alpha_j I+[x_j]_\times$, generically
invertible as its determinant is monic in $\alpha_j$. Its graph
has the full dimension four, so it lies on that same component.
The fibers at different nonzero $v_i$ identify by scaling
$(v,u)$ simultaneously. This proves the projection assertions.

A slice cover can be written using subspaces $P,R$ at the two
inputs and a subspace $H$ of the output containing the image on
$P\times R$, of cost
$\operatorname{codim}P+\operatorname{codim}R+\dim H$.
For cost $g$ the zeros on $P\times R$ have dimension at least
$8n-g$ by the dimension theorem for $\dim H$ equations, since
the origin is a solution. Thus $P\times R$ contains a top
component. Its projections force $P$ to contain the hyperplane
above and $R$ to contain all $u$ and the $i$th scalar axis.
With $v=0$ the cross products already span the $3n$ vector
outputs. If $R$ has $l$ dimensions in the scalar variables,
at least $l$ scalar coordinates are active there. Independent
variation of the $\alpha_j$ then gives at least
$l-\operatorname{codim}P$ scalar outputs modulo the vector
outputs. The cost is at least
\[
 \operatorname{codim}P+(n-l)+3n+l-\operatorname{codim}P=4n,
\]
a contradiction. The site dimension gives equality over every
field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r19:formatscube} for the slice jump]
Take the equations of $P_\Omega$ with three extra coordinates at
each site, adding the vector output
\[
                         x\times u+\left(\sum_i v_i\right)x .
\]
For empty support the cost rises from $2n$ to $2n+2$.
On singleton support it rises from $2n-1$ to $2n+2$ by
Lemma~\ref{r19:formatsrank}. On larger support it rises by
at least two. This gives the two geometric and analytic
assertions about the zero set, including the count over the
base field.

Three output slices in addition to a cover of $P_\Omega$
suffice. For the lower bound scale the second input of
$P_\Omega$ by $t$ and its first by $t^{-1}$, leaving $x,u$
unchanged. At $t=0$ the polynomial family is the direct sum of
$P_\Omega$ and the trilinear determinant. A slice cover over
the given field survives this specialization, even for finite
fields. Indeed transport the three vanishing subspaces to
$k((t))$, intersect with the respective standard $k[[t]]$
lattices and reduce modulo $t$. The intersections are saturated
free direct summands over the discrete valuation ring, so
dimensions are preserved. Vanishing specializes by multilinearity.
Slice additivity \cite{r18:gowers} now gives the matching lower
bound. Finally each local dimension dominates slice rank, proving
the minimality claims of Theorem~\ref{r19:formatscube}.
\end{proof}

\subsection{Optimal formats for two prescribed functions}
The compressed blocks can be coupled without adding dimensions.
This gives the exact least format for every sufficiently large
prescribed geometric rank. The threshold for this assertion is
explicit, though its optimality is a separate problem.

\begin{thm}[The eventual minimum in all three directions]\label{r19:formatseventual}
In the setting of Theorem~\ref{r18:ganzjoint}, let $A=D_A$
and $S=D_S$, and prescribe an integer $h\ge\max_C(A(C)-S(C))$.
Write $a_*=\max A$, $s_*=\max S$. For each level $j$ from
one to $a_*$ let $m_j$ be the size of the threshold set of
Theorem~\ref{an15:inverse} for $A\ge j$. Use $n_j$ similarly
for $S\ge j$. Define $b=\min(h,a_*)$, $r=a_*-b\le s_*$, and
\[
\begin{split}
 g_0={}&2(h-b)+\sum_{j=1}^b(4m_j-1)\\
       &+\sum_{j=1}^r(2n_j+4m_{h+j}-1)
         +\sum_{j=r+1}^{s_*}(2n_j+2).
\end{split}
\]
For every $g\ge\max(1,g_0)$ the componentwise least format
with jumps $(A,S)$, geometric rank $g$ and geometric slice rank
$g+h$ is
\[
                  (d,d,d),\qquad d=g+h+s_*.
\]
If $A=S$ and $h=0$ one may take the smaller sufficient threshold
$\sum_{j=1}^{s_*}(2n_j-1)$. The statements over number fields
allow integral models and omit at most finitely many primes.
\end{thm}
\begin{proof}
Each side must be at least $d$. Over a finite field use
arbitrarily large degrees realizing a subgroup maximizing $S$.
For a number field use Chebotarev at a generator of such a
subgroup. These choices give slice rank $g+h+s_*$.
When the two functions agree and $h=0$, take the direct sum
of the common blocks at their successive levels. This has
geometric rank $\sum_j(2n_j-1)$ and side $\sum_j2n_j$,
giving the improved threshold by adding scalar summands.

For the general assertion consider two nontrivial indicators
$\epsilon_\Lambda\le\epsilon_\Omega$ on sets of sizes $m,n$.
Take $P_\Omega$ and $U_\Lambda$ on separate variables with
the following modification to the second output block. If
$X'$ denotes the full first input of $U_\Lambda$, identified
with its output using the displayed scalar and vector coordinates,
replace its output by
\[
                 U_\Lambda(X',Y')+\zeta X',
                 \qquad \zeta=\sum_{i\in\Omega}v_i .
\]
This is equivariant. For $\zeta\ne0$ the cost of the modified
block is $4m$. Indeed the scalar equations become
$\alpha_j(v'_j+\zeta)=0$, costing $m$ in all, and the matrices
$D_j(v')+\zeta I$ have nonzero third diagonal entry. The
vector equations cost three per row by
Lemma~\ref{r19:formatsrank}, regardless of whether $\alpha_j$
is free. For $\zeta=0$ the cost is $4m-1+\epsilon_\Lambda$,
with both indicators taken zero for geometric dimension.
In the first block, empty support has cost $2n$ and $\zeta=0$.
Singleton support has cost $2n-1$ with $\zeta\ne0$ and can
occur over the residue field only if $\epsilon_\Omega=0$,
which forces $\epsilon_\Lambda=0$. All other supports together
cost at least $2n$. Hence the total minimum cost is
$2n+4m-1+\epsilon_\Lambda$, attained on empty support.
The specialization in the preceding proof removes the extra
term by scaling the first two sites of $P_\Omega$ oppositely.
Its slice lower bound, matched by covering all $4m$ additional
outputs, is $2n+4m-1+\epsilon_\Omega$. We have realized the
pair of jumps in a cube of side $2n+4m$ with equal geometric
baselines.

Now take the first $b$ analytic levels using $U$ alone, each
contributing one unit to $h$. Add $h-b$ trilinear determinants,
each also contributing one unit. Couple the remaining analytic
levels $h+j$ with slice levels $j$ for $1\le j\le r$ as above.
The required nesting follows from $A(C)-S(C)\le h$.
Use $V$ for all remaining slice levels. Geometric ranks add
to $g_0$ and the geometric slice rank to $g_0+h$. Exactly
$s_*$ blocks have a dimension exceeding their own geometric
slice rank by one. The total side is therefore $g_0+h+s_*$,
and the two jumps add as in Theorem~\ref{r18:ganzjoint}.
Adjoining $g-g_0$ scalar summands proves the claim.
\end{proof}

The proof determines each minimum once the baseline is in the
specified range. It does not require that all prime classes
maximize both jumps simultaneously. For example a single
indicator of failure of divisibility by $N\ge2$ may use the
permutation set of size $N$ with the regular cyclic action.
For the single-orbit indicator this gives the optimal cube of
side $2N$ at geometric rank $2N-1$ over every finite field,
using one common block directly. Only for
$N=2$ does the small-side obstruction alone prove that this
baseline itself is least among all realizations.

\subsection{A lower bound when the baselines are free}
The zeros of the analytic jump give a restriction independent
of the chosen construction. We use the bidegrees of the
components, so that each Frobenius orbit must fit entirely
in one coefficient bound.

\begin{prop}[A necessary partition of first zero degrees]\label{r19:formatsbound}
Let $\delta(m)$ be a nonconstant analytic jump along extensions
of a finite field and let $D$ consist of those positive integers
$m$ with $\delta(m)=0$ for which $\delta(e)>0$ at every proper
positive divisor $e\mid m$. If a trilinear form with geometric
rank $g$ realizes this pattern, there is a partition
$D=\coprod_{i=1}^{g-1}D_i$ with
\[
         \sum_{m\in D_i}m\le\binom gi,\qquad
         \min(a,b,c)\ge g+\max_m\delta(m)
\]
for its format $(a,b,c)$. In particular for
$\delta(m)=\mathbf 1_{\{N\nmid m\}}$ one must have
$N\le\binom{g}{\lfloor g/2\rfloor}$.
\end{prop}
\begin{proof}
The second inequality follows by taking growing extensions
in a maximizing residue class and bounding analytic rank by
slice rank. In particular all sides exceed $g$. A top component
of the bilinear zero locus cannot be contained in either axis
since those have codimensions $a$ and $b$. Each is preserved
by the connected torus rescaling the two factors. Projectivizing
in both therefore gives distinct codimension-$g$ components in
$\mathbb P^{a-1}\times\mathbb P^{b-1}$, preserving the Frobenius
action. The common zero scheme there is cut out by forms of
bidegree $(1,1)$ and has codimension $g$.

Write $H_1,H_2$ for the two hyperplane classes. Over the algebraic
closure take $g$ general linear combinations of the given
equations. They cut properly at each step: before the last
cut, no component of the partial intersection is contained in
the base locus by the codimension inequality, and one can
avoid finitely many proper linear subspaces of choices.
Consequently the product class $(H_1+H_2)^g$ contains every
geometric top component with positive multiplicity. By the
projective bundle formula and intersection with complementary
general linear sections \cite[Chapters~2--3]{r19:formatsFulton},
the class of each component has nonnegative integral coefficients
in the monomials $H_1^i H_2^{g-i}$, at least one positive by
its positive Segre degree. Frobenius preserves these coefficients.
The extreme coefficients of the product class are one, so no
nontrivial orbit can contribute there.

The point-count criterion and Theorem~\ref{an15:test} identify
the zero degrees with multiples of the Frobenius orbit lengths
on these components. Thus every $m\in D$ is itself an orbit
length, and $1\notin D$ by nonconstancy. Select one orbit for
each $m$ and assign it to a positive coefficient of its class.
The total assigned to index $i$ is bounded by the coefficient
of the product class, as asserted.
\end{proof}

If $g_{\min}$ denotes the least positive integer passing
these necessary tests and the low-rank exclusions in
Corollary~\ref{r19:formatsfirst}, then $g_{\min}+\max\delta$
is a lower bound on each side. For instance an indicator of
nondivisibility by seven requires $g\ge5$ since $\binom42=6$.
No claim of sufficiency is made for the partition test.

The exact diagnostic \texttt{verify\_formats19.py} checks the
perturbed determinant and rank conditions over the prime fields
of orders $2,3,5,7$ on all $134\,067$ matrices, and the row
rank inequalities on $19\,901$ support vectors for four choices
of coefficients. These computations test the linear algebra.
They do not certify geometric components or optimality.

\section{Quadratic splitting through rank four and the cubic minimum}\label{ganz26:sec}

The partition estimate of Proposition~\ref{r19:formatsbound}
charges each orbit to one coefficient of an intersection class.
Here we use both projections of the bilinear zero locus. When no top
component is rational, each forces a strict inequality
between their codimensions and the geometric rank. In small rank
this leaves a hypersurface on at least one side, where the
multiplicity of a determinant bounds the orbit length.

\subsection{Two projections and one determinant}

Let $T$ be a trilinear form on $X,Y,W$ over $k=\mathbf F_q$,
write $M(x):Y\to W^*$ for contraction, and put
$Z=\{(x,y):M(x)y=0\}$. Work geometrically unless the field is
specified. Suppose that $Z$ has codimension $g$ and has no
Frobenius-fixed geometric top component. Write $\rho_X$ for the
generic rank of $M(x)$, and define $\rho_Y$ by exchanging
the two variables. For a top component $C$ let $A,B$ be the
closures of its projections to $X,Y$, of codimensions $a,b$.

\begin{prop}[Projection and multiplicity bounds]\label{ganz26:proj}
One has
\[
  \rho_X,\rho_Y\ge g+1,\qquad a,b\ge1,\qquad a+b\le g-1 .
\]
If $a=1$ and $C$ has orbit length $m$, then
\[
 m\deg(A)(\rho_X-g+1)\le\rho_X,
 \qquad m\le\lfloor(g+1)/2\rfloor .
\]
The analogous assertions hold with $X,Y$ exchanged.
\end{prop}

\begin{proof}
Above the open set of generic rank the kernel is a vector
bundle. Its closure is irreducible, defined over $k$, and has
codimension $\rho_X$. Equality with $g$ would give a fixed
top component, and smaller codimension is impossible.
The same holds on the other side. More generally the generic
rank over $A$ is $g-a$. Indeed the full kernel bundle on its
dense constant-rank open has irreducible closure containing
$C$, hence equal to $C$. This proves $a\ge1$, and similarly
$b\ge1$. It also shows that $C$ and $A$ have the same orbit
length.

Containment in $A\times B$ gives $a+b\le g$. Equality forces
$C=A\times B$. The product of their linear spans still lies in $Z$
by bilinearity. For $U\subseteq X_{\bar k}$ let $U^\circ$ consist
of the vectors of $Y_{\bar k}$ killed by all $M(u)$ for $u\in U$.
Then $d(U)=\dim U+\dim U^\circ\le\dim Z$. Equality holds for
$U=\langle A\rangle$, since $U^\circ$ contains $\langle B\rangle$.
The identities
\[
 (U+V)^\circ=U^\circ\cap V^\circ,\qquad
 (U\cap V)^\circ\supseteq U^\circ+V^\circ
\]
give $d(U+V)+d(U\cap V)\ge d(U)+d(V)$ by the dimension
formula. Thus maximizers are closed under sums. Their unique
largest member is fixed by Frobenius, as is its annihilator.
Reduced echelon bases show that both spaces descend to $k$.
Their product is an irreducible closed subset of $Z$ of full
dimension and hence a fixed top component, a contradiction.
This is the maximal-subspace argument of
\cite[Theorem~12.1]{an15:Ganz} used in Proposition~\ref{r18:ganzslots}.

Now take $a=1$. Choose a nonzero $\rho_X$-minor of $M$.
At the generic point of each conjugate hypersurface its
reduction has rank at most $g-1$. Over the discrete valuation
ring obtained by localizing at that irreducible equation, unit
pivots eliminate at most $g-1$ rows before the remaining entries
all belong to the maximal ideal. Thus the minor vanishes to
order at least $\rho_X-g+1$. The distinct conjugate equations
are relatively prime in pairs. Comparing degrees gives the
first bound. The ratio $\rho_X/(\rho_X-g+1)$ is at most
$(g+1)/2$ since $\rho_X\ge g+1$.
\end{proof}

The argument also strengthens the general partition test.
In the notation there, charge every chosen orbit of length $m$
to \emph{both} indices $a$ and $g-b$. These indices are
distinct by Proposition~\ref{ganz26:proj}, and the total charge
at index $i$ is at most $\binom gi$. Indeed the coefficient at
$a$ in the class of the projectivized component is positive.
Intersect first on the $X$ side with a general projective
$a$-plane. It meets the projection in positive degree on the
open set of the kernel bundle. A general $(g-a)$-plane on
the other side meets each resulting projective linear fiber
in one point. The other coefficient follows by symmetry.
The same proper-intersection bound as in
Proposition~\ref{r19:formatsbound} now applies to the two
charges simultaneously.

\subsection{The possible size of an odd jump}

For $g\le4$ at least one projection is a hypersurface.
The preceding proposition forces $g\in\{3,4\}$, orbit length
two and projection degree one on that side. For $g=4$ the
determinant inequality allows generic rank six as well as five.
We eliminate six by examining the intersection of the two
conjugate hyperplanes.

\begin{lem}[The even-rank endpoint]\label{ganz26:even}
Suppose $g$ is even and a top component projects to a
hyperplane in $X$ with orbit length two. Then
$\rho_X<2(g-1)$.
\end{lem}
\begin{proof}
The determinant inequality gives the weak bound. Suppose equality
holds and put $r=g-1$. Let $H_1,H_2$ be the conjugate hyperplanes,
and $J=H_1\cap H_2$. On either hyperplane every matrix has
rank at most $r$. Choose a general triple
$(x_1,x_2,z)\in H_1\times H_2\times J$ and put
$A_i=M(x_i)$, $D=M(z)$. Since $H_1+H_2=X$, we have
$\rk(A_1+A_2)=2r$. Hence the images of the two rank-$r$
matrices are disjoint and $\ker A_1+\ker A_2=Y$. For the
second statement use the same rank argument on the transposes.

For each $i$, $A_i+tD$ has rank at most $r$ identically in $t$.
Putting $A_i$ in identity-block form and comparing the linear
terms of its bordered $(r+1)$-minors gives
$D(\ker A_i)\subseteq\operatorname{im} A_i$.
Consequently
\[
              \rk D=\dim D(\ker A_1)+\dim D(\ker A_2).
\]
The two dimensions agree generically. They are constant on a
common dense open set by the rank conditions, and Frobenius
followed by interchange of the first two entries of the triple
interchanges the two generic values. Thus the generic rank on
$J$ is even and at most the odd integer $r$, hence at most
$g-2$. The subspace $J$ is defined over $k$ and has codimension
two. The closure of its generic kernel bundle is therefore
a fixed irreducible subset of $Z$ of codimension at most $g$,
a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ganz26:main}]
A nonconstant jump excludes a fixed top component by
Theorem~\ref{an15:test} and the point count. Through rank
four every orbit has length two as above. Thus the leading
jump is zero in even degrees and a positive integer in odd
degrees. Choose a hypersurface projection, exchanging $X,Y$
if necessary. For $g=3$ the determinant bound gives
$\rho_X\le4$. For $g=4$ the preceding lemma gives
$\rho_X\le5$. In either case every contraction has rank at most
$g+1$. Formula~\eqref{an15:count} bounds the bias below by
$Q^{-(g+1)}$ over every extension of cardinality $Q$. The
positive jump is therefore one.

The indicator of nondivisibility by three has a different
zero set. It requires $g\ge5$, and each side is then at least
six by Proposition~\ref{r19:formatsbound}. For the reverse
bounds take the single three-cycle in the common block
$P_\Omega$ of Theorem~\ref{r19:formatscube}. It has geometric
rank and geometric slice rank five, side six, and both jumps
are the required indicator over every finite base field.
\end{proof}

In particular the amplitude bound in
\cite[Question~17.4]{an15:Ganz} holds through geometric rank
four. The amplitude is zero in the constant case and otherwise
one with $g\ge3$. Tomar's cyclic-arc examples \cite{r18:tomar}
disprove the bound in general. Our minimum concerns the size
of any realization of the prescribed period-three indicator.
The conclusion classifies the leading analytic jump through
rank four. It does not classify the underlying rank-four forms
or prescribe their slice jumps. The two-index estimate is a
necessary condition in higher ranks.

\section{Limitations and open problems}\label{s:open}
Theorem~\ref{r19:formatseventual} determines the minimum format
above an explicit threshold. For prescribed admissible jumps and
gap $h$, what is the least geometric rank from which this formula
holds for every larger baseline? For $d\ge4$, which formats are
componentwise minimal for the jump $\mathbf1_{\{d\nmid m\}}$
when the slice jump is required to agree? The two projection
bounds give necessary conditions. The rank-four argument uses a
hypersurface projection and supplies no general amplitude bound.
\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
The two enumerations in \path{calculos} can be checked against their respective JSON Lines files, one record per test.

The program \path{calculos/ganz18_check.py} computes zero counts for the two blocks of Lemma~\ref{r18:ganzblocks} over the binary field. The analytic block gives $132096,56320$ and the slice block $69120,45568$. The program \path{calculos/verify_formats19.py} tests the support choices and perturbations in Section~\ref{r19:formats}. These examples supplement the argument over general fields.

\section*{Provenance and review}
ChatGPT and Codex assisted with mathematical development, literature searches, computation, writing and editing. The arguments are offered for independent review. No formal verification, complete human certification or assertion of priority is implied.

\end{document}